\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{pdftitle={New Hadamard orders via multiplicative functions},pdfauthor={Alexander Kolpakov},colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Fcal}{\mathcal F}
\newcommand{\Acal}{\mathcal A}
\newcommand{\vtt}{v_2}
\newcommand{\HH}{\operatorname{H}}
\title{New Hadamard orders\\via multiplicative functions}
\author{Alexander Kolpakov}
\date{29 November 2026}
\begin{document}
\maketitle
\begin{abstract}
A fixed system of periodic T-matrices of length $631$ gives Hadamard
matrices of orders $1262(q+1)q^r$ for prime powers $q\equiv1\pmod4$
and $r\geq0$, and $631(q+1)$ for prime powers $q\equiv3\pmod4$.
We combine these constructions with classical products, using the
fixed design only once. We determine the leading interval counts
for the two base families and their doublings. Two independent
source parameters already give more than any fixed multiple of
$N/\log N$ distinct orders in $[N,\lambda N]$, for fixed $\lambda>1$.
Adding Paley factors gives the larger counting scale supplied by
Ford's theorem on multiplicative-function values.
\end{abstract}

\section{Introduction}\label{sec:intro}

A real Hadamard matrix of order $n$ is an $n\times n$ matrix $H$ with
entries in $\{1,-1\}$ such that $HH^{\mathsf T}=nI_n$. Write $\HH(n)$
when such a matrix exists. Apart from $1$ and $2$, its order must be
divisible by four. The Hadamard conjecture asserts that this necessary
condition is sufficient.

Our companion paper~\cite{companion} constructs periodic T-matrices of
length $631$ and a full orthogonal design of order $2524$ and type
$(631,631,631,631)$. Here we ask what further existence statements follow
from reusing that structure. We obtain two uniform prime-power families,
combine several parameters while using the fixed design only once,
and count the resulting distinct orders. We use classical substitution,
recurrence and product theorems, attributed as they enter the proofs. We count outputs of these constructions; priority
for individual orders is recorded in the companion paper.

For a positive integer $t$, put
\begin{equation}\label{eq:F}
 \begin{split}
 \Fcal_t&=\{2t(q+1)q^r:q\equiv1\pmod4\text{ a prime power},\ r\geq0\},\\
 \mathcal G_t&=\{t(q+1):q\equiv3\pmod4\text{ a prime power}\}.
 \end{split}
\end{equation}
These are sets of integers: repeated parameterizations contribute
only one order. Our principal construction statements are as follows.

\begin{theorem}[Families from the fixed design]\label{thm:main}
Every order in $\Fcal_{631}\cup\mathcal G_{631}$ admits a real Hadamard
matrix. More generally, for every $k\geq1$, prime powers
$q_i\equiv1\pmod4$ and integers $r_i\geq0$, the following two orders
admit real Hadamard matrices:
\begin{align}
 &1262\prod_{i=1}^k(q_i+1)q_i^{r_i},\label{eq:main-structured}\\
 &2^{2+\lceil7(k-1)/11\rceil-k}\,631
       \prod_{i=1}^k(q_i+1)q_i^{r_i}.\label{eq:main-mixed}
\end{align}
The first product preserves a symmetric commuting quadruple before
substitution. The second uses the classical products of two, four and
twelve Hadamard matrices to reduce the power of two in the final order.
\end{theorem}

In both products the multiplier $631$ occurs only once. The comparison
with an ordinary order-$2524$ Hadamard matrix is also useful. Combining
that matrix with $k$ ordinary Williamson inputs sometimes gives the
same order as \eqref{eq:main-mixed}; for $k=4$ and $k=12$, using the
design on one input halves that order. Section~\ref{sec:products}
gives the precise comparison. This identifies the benefit of the
additional structure even when $\HH(2524)$ is already known.

For the interval counts, let
\[
 \mathcal D_t^{+}=\{2^dn:n\in\Fcal_t\cup\mathcal G_t,\ d\geq0\}.
\]
\begin{corollary}\label{cor:main-counts}
For every fixed $\lambda>1$, as $N\longrightarrow\infty$,
\begin{align}
 \#\bigl(\Fcal_{631}\cap[N,\lambda N]\bigr)
 &\sim\frac{(\lambda-1)N}{2524\log N},\label{eq:count}\\
 \#\bigl((\Fcal_{631}\cup\mathcal G_{631})\cap[N,\lambda N]\bigr)
 &\sim\frac{3(\lambda-1)N}{2524\log N},\label{eq:main-union}\\
 \#\bigl(\mathcal D_{631}^{+}\cap[N,\lambda N]\bigr)
 &\sim\frac{3(\lambda-1)N}{1262\log N}.\label{eq:main-doubling}
\end{align}
\end{corollary}

Each of these families therefore meets every sufficiently large
interval $[N,\lambda N]$. Products give larger sets: even two independent
source parameters yield more than any fixed multiple of $N/\log N$
distinct orders. We first prove the two uniform constructions, then
explain how to reuse the design in products, and finally count their
orders.

For context, de~Launey and Gordon~\cite{density}, using Ford's
work~\cite{ford}, obtain the general Hadamard-order lower bound
\[
 \frac{x}{\log x}
 \exp\{(C+o(1))(\log\log\log x)^2\},\qquad
 C=0.8178146\ldots.
\]
Classical products with Paley matrices give this same scale in each
fixed-ratio interval for a family built from any fixed Hadamard seed.
We include that consequence to place our order counts in context;
it is not a new general density bound. Ford's theorem counts distinct
shifted-prime products, resolving the repeated-representation problem.
Its application is proved in Appendix~\ref{app:ford}.
Appendix~\ref{app:matrix} gives a further consequence of the companion
paper's rank comparison: families of mutually inequivalent matrices
at the doubled orders.

\section{Two uniform constructions}\label{sec:constructions}

The first family uses a full orthogonal design of type $(t,t,t,t)$.
The second uses the additional periodic T-matrix structure. Both
ingredients are available at $t=631$.

\subsection{The fixed design and substitution}

For a positive integer $t$, suppose that $X_0,X_1,X_2,X_3$ are matrices
of order $4t$, with entries in $\{0,1,-1\}$, satisfying
\begin{align}
 X_iX_i^{\mathsf T}&=tI_{4t},\label{eq:Xi}\\
 X_iX_j^{\mathsf T}+X_jX_i^{\mathsf T}&=0\quad(i\ne j).\label{eq:Xcross}
\end{align}
At every position, require exactly one of the four matrices to have a
nonzero entry. Equivalently, $\sum_i x_iX_i$ is a full orthogonal design
of type $(t,t,t,t)$. The companion paper~\cite{companion} constructs such
a quadruple for $t=631$ from an explicit periodic T-matrix witness. We use that fixed design
throughout; the prime-power parameter below is independent of its construction.

\begin{proposition}[Cooper--Wallis substitution]\label{prop:sub}
Suppose \eqref{eq:Xi}--\eqref{eq:Xcross} and the support partition hold.
Let $A_0,A_1,A_2,A_3$
be symmetric, pairwise commuting sign matrices of order $w$ such that
\begin{equation}\label{eq:Asum}
 \sum_{i=0}^3 A_i^2=4wI_w.
\end{equation}
Then
\begin{equation}\label{eq:sub}
 H=\sum_{i=0}^3X_i\otimes A_i
\end{equation}
is a real Hadamard matrix of order $4tw$.
\end{proposition}

\begin{proof}
Each entry has exactly one nonzero summand, which is a product of two
signs. For $i\ne j$, symmetry and commutativity give
$A_iA_j^{\mathsf T}=A_jA_i^{\mathsf T}$. The two corresponding terms
in $HH^{\mathsf T}$ therefore cancel by \eqref{eq:Xcross}. The diagonal
terms give
\[
 HH^{\mathsf T}
 =tI_{4t}\otimes\sum_i A_iA_i^{\mathsf T}
 =4twI_{4tw}.
\]
\end{proof}

This is the classical substitution of Cooper and Wallis~\cite[Theorem~3]{cw}.
For group-developed inputs it can also be read as restriction of scalars
from a rational group algebra: multiplication by a group polynomial
becomes its regular-action matrix. Formula \eqref{eq:sub} retains the
whole action; the support partition proves that its final entries are signs.

We call a quadruple satisfying the hypotheses on the $A_i$ a
\emph{symmetric Williamson-type quadruple} of order $w$.

\subsection{The finite-field core}

Fix a prime power $q\equiv1\pmod4$. Let $\chi$ be the quadratic
character of $\F_q$, extended by $\chi(0)=0$, and define
\[
 K_{x,y}=\chi(y-x)\qquad(x,y\in\F_q).
\]
Write $J$ for the all-one matrix of order $q$. The needed identities are
\begin{equation}\label{eq:Paley}
 K^{\mathsf T}=K,\qquad K^2=qI-J,\qquad KJ=JK=0,\qquad J^2=qJ.
\end{equation}
Here $K$ has zero diagonal and signs elsewhere. Symmetry follows from
$\chi(-1)=1$, and the row sum is zero because exactly half the nonzero
field elements are squares.

For completeness, the character sum behind the second identity is
\[
 \sum_{s\in\F_q}\chi\bigl(s(s+1)\bigr)=-1.
\]
Indeed the number of solutions of $y^2=s(s+1)$ is both $q$ plus this
sum and $q-1$: the change of variables
$u=2s+1-2y$, $v=2s+1+2y$ identifies the solutions with $uv=1$.
Rescaling the summation variable gives inner product $-1$ for distinct
rows of $K$; a row has squared norm $q-1$. Hence $KK^{\mathsf T}=qI-J$,
as required. These calculations use only that the characteristic is odd.

\subsection{Strong starters and Spence's recurrence}

Turyn's theorem~\cite{turyn}, in the form recorded by Seberry and
Balonin~\cite[Theorem~2 and Lemma~1]{sb}, supplies symmetric commuting
circulants $R,S$ of order $w_0=(q+1)/2$ such that $S,R+I,R-I$ have sign
entries and
\begin{equation}\label{eq:RS}
 R^2+S^2=qI.
\end{equation}
Begin with the four sign matrices
\[
 D_0=E_0=S,\qquad F_0=R+I,\qquad G_0=R-I.
\]
They satisfy two identities, stronger than their total Williamson norm:
\begin{align}
 M_0 &:=(D_0-E_0)^2+(F_0-G_0)^2=4I,\label{eq:M0}\\
 P_0 &:=(D_0+E_0)^2+(F_0+G_0)^2=4qI.\label{eq:P0}
\end{align}
These follow at once from \eqref{eq:RS}. Keeping both identities is the
point that allows the recurrence to work for every stage.

For a pair $(U,V)$ define
\begin{equation}\label{eq:rec}
 \begin{split}
 U'&=\frac{U-V}{2}\otimes J+
                \frac{U+V}{2}\otimes(K+I),\\
 V'&=\frac{U-V}{2}\otimes J+
                \frac{U+V}{2}\otimes(K-I).
 \end{split}
\end{equation}
Apply this to $(D_r,E_r)$ and $(F_r,G_r)$ to obtain the next four
matrices. This is Spence's recurrence~\cite[Theorem~4]{spence}. Each step
multiplies their common order by $q$, so their order at stage $r$ is
\begin{equation}\label{eq:wr}
 w_r=\frac{q+1}{2}q^r.
\end{equation}

\begin{lemma}\label{lem:rec}
For every $r\geq0$, the four matrices are symmetric commuting sign
matrices, and
\begin{equation}\label{eq:MP}
 \begin{split}
 M_r &:=(D_r-E_r)^2+(F_r-G_r)^2=4q^rI_{w_r},\\
 P_r &:=(D_r+E_r)^2+(F_r+G_r)^2=4q^{r+1}I_{w_r}.
 \end{split}
\end{equation}
Consequently their squared matrices sum to $4w_rI_{w_r}$.
\end{lemma}

\begin{proof}
For two corresponding signs $u,v$, exactly one of $(u-v)/2$ and
$(u+v)/2$ is nonzero, and that value is a sign. The matrices $J,K+I,K-I$
all have sign entries. Thus \eqref{eq:rec} gives signs. The first tensor
factors belong to the commutative algebra generated by the old four
matrices, and the second factors belong to the commutative algebra
generated by $I,J,K$. Symmetry and commutativity are therefore preserved.

Adding and subtracting \eqref{eq:rec} gives
\[
 U'-V'=(U+V)\otimes I,\qquad
 U'+V'=(U-V)\otimes J+(U+V)\otimes K.
\]
The mixed products in the square of the latter expression vanish by
$JK=KJ=0$. Applying \eqref{eq:Paley} to both pairs yields
\begin{equation}\label{eq:MPstep}
 \begin{split}
 M_{r+1}&=P_r\otimes I,\\
 P_{r+1}&=qP_r\otimes I+(qM_r-P_r)\otimes J.
 \end{split}
\end{equation}
Equations \eqref{eq:M0}--\eqref{eq:P0} start the induction. Under
\eqref{eq:MP}, the coefficient $qM_r-P_r$ is zero, proving the next
stage. Finally,
\[
 D_r^2+E_r^2+F_r^2+G_r^2
 =\tfrac12(M_r+P_r)=2(q+1)q^rI_{w_r}=4w_rI_{w_r}.
\]
\end{proof}

An arbitrary Williamson quadruple cannot replace the starter above:
its total norm need not give $P_0=qM_0$, and the $J$ term in
\eqref{eq:MPstep} would then remain. The strong starter condition is
part of the construction.

\begin{theorem}\label{thm:uniform}
Whenever a full orthogonal design of type $(t,t,t,t)$ exists,
\[
 \HH\bigl(2t(q+1)q^r\bigr)
 \quad\text{for all prime powers }q\equiv1\pmod4\text{ and }r\geq0.
\]
In particular this holds for $t=631$.
\end{theorem}

\begin{proof}
Use Lemma~\ref{lem:rec} in Proposition~\ref{prop:sub}. By
\eqref{eq:wr}, the resulting Hadamard order is
$4tw_r=2t(q+1)q^r$.
\end{proof}

This combines Turyn's starters, Spence's recurrence and the fixed
design. For other values of $t$, the same conclusion holds whenever
a full orthogonal design of the stated type is available.

\subsection{A second family from the periodic T-matrices}

The design at $t=631$ comes from four periodic T-matrices. We now
use this additional structure to obtain the second prime-power family. Let
$T_1,\ldots,T_4$ be circulant $\{0,1,-1\}$-matrices of order $t$,
with disjoint supports partitioning all entries and
$\sum_kT_kT_k^{\mathsf T}=tI_t$. These conditions hold for the explicit
T-matrices at $t=631$.

A negacyclic matrix is a polynomial in the signed cyclic shift $Q_s$
whose wrap-around entry is $-1$, so $Q_s^s=-I_s$. This algebra is
commutative and closed under transpose. Its reversing permutation
$J_s$ satisfies $J_sQ_sJ_s=Q_s^{\mathsf T}$.

\begin{lemma}[Block substitution]\label{lem:Tblock}
If a Hadamard matrix of order $4s$ is a $4\times4$ array of negacyclic
blocks of order $s$, then periodic T-matrices of order $t$ give
$\HH(4st)$.
\end{lemma}

The classical circulant version is Seberry and
Yamada~\cite[Theorem~4, printed p.~105]{syproducts}. The proof in
Appendix~\ref{app:structured} gives the entry and Gram calculation for
the negacyclic case, using its transpose-reversing permutation.

\begin{lemma}\label{lem:Paleyfourblocks}
For every prime power $q\equiv3\pmod4$, the Paley matrix of order
$q+1$ is equivalent to a $4\times4$ array of negacyclic blocks of order
$(q+1)/4$.
\end{lemma}

The required block input is also supplied by the classical
negaperiodic Golay-pair route: Balonin and \DJ{}okovi\'c~\cite[Propositions~2
and~8]{ngpairs} give a Hadamard matrix of order $q+1$ in a two-by-two
negacyclic form. Splitting each block's even and odd coordinates gives
the four-by-four form needed here. Appendix~\ref{app:structured} records
this reindexing and a direct proof for the Paley matrix itself.

Choose a cyclic subgroup of order $(q+1)/2$ in the norm-one group
of $\F_{q^2}^{\times}$. Its action on the projective line over
$\F_q$ has four orbits, giving the four block rows. The proof in Appendix~\ref{app:structured} includes
the sign switching that gives a negative wrap-around sign. This sign
is retained in the block algebra throughout the substitution.

\begin{corollary}\label{cor:PaleyT}
For every $t$ with verified periodic T-matrices,
\[
 \HH\bigl(t(q+1)\bigr)
 \qquad(q\equiv3\pmod4\text{ a prime power}).
\]
In particular, this holds at $t=631$.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:Tblock} to Lemma~\ref{lem:Paleyfourblocks}.
\end{proof}

\section{Reusing the fixed design}\label{sec:products}

\subsection{Combine the quadruples before substitution}

The fixed design need only be used once. Seberry and Yamada's product
for Williamson-type matrices~\cite[Corollary~25]{syproducts} combines
Williamson-type quadruples before substitution. We use its symmetric
case:

\begin{proposition}\label{prop:WTproduct}
A symmetric commuting sign quadruple of order $u$ whose squares sum to
$4uI$, together with one of order $v$ whose squares sum to $4vI$, gives
such a quadruple of order $2uv$.
\end{proposition}

The construction uses four disjoint support blocks from the first
quadruple and substitutes the second quadruple into them. Their norm
identity gives $8uvI$, and the tensor-factor algebras preserve symmetry
and commutativity. The complete blocks and calculation are in
Appendix~\ref{app:structured}.

\begin{corollary}\label{cor:sourceproduct}
Suppose the fixed design exists for $t$. For every $k\geq1$, choose
independently prime powers $q_i\equiv1\pmod4$ and integers $r_i\geq0$,
$1\leq i\leq k$. Then
\[
 \HH\left(2t\prod_{i=1}^k(q_i+1)q_i^{r_i}\right).
\]
\end{corollary}

\begin{proof}
The recurrence supplies source widths
$w_i=(q_i+1)q_i^{r_i}/2$. Repeated products in
Proposition~\ref{prop:WTproduct} give a symmetric commuting quadruple
of width $2^{k-1}\prod_iw_i$. Substituting once gives order
$4t\,2^{k-1}\prod_iw_i=2t\prod_i(q_i+1)q_i^{r_i}$.
\end{proof}

This product preserves a symmetric commuting quadruple for further
substitutions, while using the fixed design only once. If only the final
Hadamard matrix is needed, the four- and twelve-input products below can
give smaller orders.

\subsection{Products of Hadamard matrices}

The following classical products require only Hadamard matrices as
inputs. For positive integer parameters, they give
\begin{equation}\label{eq:products}
 \begin{array}{c@{\quad\Longrightarrow\quad}l}
 \HH(4a),\ \HH(4b)&\HH(8ab),\\
 \HH(4a_1),\ldots,\HH(4a_4)&\HH(16a_1a_2a_3a_4),\\
 \HH(4a_1),\ldots,\HH(4a_{12})&\HH(512\prod_{i=1}^{12}a_i).
 \end{array}
\end{equation}
The first is the Agayan--Sarukhanyan product, as proved in
de Launey~\cite[Section~2]{twelve}. The second is due to Craigen,
Seberry and Zhang~\cite[Theorem~1]{four}; the third is due to
de Launey~\cite[Section~3]{twelve}. Repeated inputs are allowed, and
there is no coprimality, oddness or symmetry assumption. We also allow
ordinary Kronecker products and doubling.

\subsection{The exact power-of-two cost}

Write an input order as $4a$. Combining $s$ normalized orders by
the three rules in \eqref{eq:products} gives $4\cdot2^d\prod a_i$,
where
\[
 (s,d)=(2,1),\ (4,2),\ (12,7).
\]
Each such operation reduces the number of remaining factors by $s-1$.
For $k\geq1$, let
\begin{equation}\label{eq:cost}
 \begin{split}
 c(k)=\min\{u_2+2u_4+7u_{12}:\;&u_2,u_4,u_{12}\geq0,\\
                         &u_2+3u_4+11u_{12}=k-1\}.
 \end{split}
\end{equation}
The minimum is over nonnegative integers and exists because binary
operations alone suffice. It has a simple closed form:
\begin{equation}\label{eq:dp}
 c(k)=\left\lceil\frac{7(k-1)}{11}\right\rceil.
\end{equation}
To see this, each cost is at least $7/11$ times the corresponding leaf
reduction, giving the lower bound. Write $k-1=11s+r$, $0\leq r\leq10$.
Choose $s$ twelve-input nodes, $\lfloor r/3\rfloor$ four-input nodes
and $r\bmod3$ binary nodes. Their cost is
\[
 7s+2\lfloor r/3\rfloor+(r\bmod3)
 =7s+\lceil7r/11\rceil,
\]
where the equality is checked for the eleven possible remainders.
This attains the lower bound.

\begin{proposition}\label{prop:cost}
Given $k$ Hadamard input orders $4a_1,\ldots,4a_k$,
the least output order obtainable using every input once and the rules
in \eqref{eq:products}, Kronecker products and doubling
is
\begin{equation}\label{eq:output}
 2^{2+c(k)}\prod_{i=1}^ka_i
 =2^{2+\lceil7(k-1)/11\rceil}\prod_{i=1}^ka_i.
\end{equation}
All its doublings are also obtainable. The minimum is taken over these
products of Hadamard matrices; products of structured quadruples are
considered separately in Proposition~\ref{prop:WTproduct}.
\end{proposition}

\begin{proof}
A tree with $k$ leaves and the indicated internal arities satisfies
$\sum(s-1)u_s=k-1$. Its powers of two multiply, giving the cost in
\eqref{eq:cost}. Conversely any such internal-node counts can be
realized: begin with one leaf and repeatedly replace a leaf by a node
with its prescribed number of children. Labels can then be assigned to
the resulting $k$ leaves in any order. This proves attainability of the
minimum. A Kronecker operation on two normalized inputs has cost two;
replacing it by the binary rule of cost one and a doubling gives the
same order. Kronecker nodes and extra doublings therefore cannot improve
the minimum.
\end{proof}

For example,
\[
\begin{array}{c|rrrrrr}
 k&1&2&3&4&12&64\\\hline
 2+c(k)&2&3&4&4&9&43
\end{array}
\]
The table gives the minimum cost within the stated product rules.

\subsection{Use the fixed design once in the product}

A symmetric Williamson-type quadruple of order
$w_i=(q_i+1)q_i^{r_i}/2$ already gives $\HH(4w_i)$ by the classical
Williamson array, before the fixed design is used. Equivalently, use
Proposition~\ref{prop:sub} with the standard orthogonal design of order
four, so $t=1$. We may therefore apply the design
to one quadruple and use the other $k-1$ Hadamard matrices directly.

\begin{corollary}\label{cor:multi}
Suppose the fixed design exists for $t$. Choose independently prime powers
$q_i\equiv1\pmod4$ and integers $r_i\geq0$, for $1\leq i\leq k$.
Then
\begin{equation}\label{eq:multi}
 \HH\left(2^{2+c(k)-k}t\prod_{i=1}^k(q_i+1)q_i^{r_i}\right).
\end{equation}
In particular, four inputs give order
$t\prod_{i=1}^4(q_i+1)q_i^{r_i}$, and twelve give
$(t/8)\prod_{i=1}^{12}(q_i+1)q_i^{r_i}$.
\end{corollary}
\begin{proof}
Apply the optimal product tree to the $k$ input orders
$4tw_1,4w_2,\ldots,4w_k$. Their normalized product is
$t\prod_iw_i$, giving $4\cdot2^{c(k)}t\prod_iw_i$.
\end{proof}

To compare with an ordinary Hadamard input, set all variables of the
design equal to one, giving $\HH(4t)$. Combining this matrix with all
$k$ ordinary Williamson inputs gives
$\HH(4\cdot2^{c(k+1)}t\prod_iw_i)$. Formula \eqref{eq:multi} halves
this order when $c(k+1)=c(k)+1$ and agrees with it when
$c(k+1)=c(k)$. The orders agree for $k=3$; using the design on one
input saves a factor of two for $k=4$ and $k=12$. At $t=631$,
$\HH(2524)$ was already known independently, so this comparison
isolates the benefit of its additional T-matrix structure.

Applying the design to every input instead gives an order larger
by $t^{k-1}$. The single-use formula avoids those repeated factors
without changing the classical multiplication rules.

\section{Counting distinct orders}\label{sec:counts}

The constructions may give the same integer from different parameters.
We count distinct orders throughout. All logarithms are natural;
$\log_j x$ denotes the $j$-fold iterated logarithm. All interval
estimates below hold for each fixed ratio $\lambda>1$.

\subsection{The first prime-power family}

The arithmetic count for $\Fcal_t$ makes sense for every fixed positive
integer $t$. Its interpretation as a family of Hadamard orders uses the
design hypothesis in Theorem~\ref{thm:uniform}.

\begin{proposition}\label{prop:count}
For every fixed $t\geq1$ and $\lambda>1$,
\[
 \#\bigl(\Fcal_t\cap[N,\lambda N]\bigr)
 \sim\frac{(\lambda-1)N}{4t\log N}.
\]
\end{proposition}

\begin{proof}
First take $r=0$ and $q=p$ prime. The map $p\mapsto2t(p+1)$ is
injective. The prime number theorem in the fixed progression
$1\pmod4$~\cite[Theorem~5.10]{kedlaya} says
\[
 \pi(x;4,1)\sim\frac{x}{2\log x}.
\]
Its difference at $\lambda N/(2t)-1$ and $N/(2t)-1$ is
$(\lambda-1)N/(4t\log N)$ asymptotically. Subtraction is valid here
because the two arguments have a fixed ratio greater than one and each
error is $o(N/\log N)$.

We bound all remaining parameter choices up to $X=\lambda N$. The
number of nonprime prime powers $q\leq X$ is at most
\[
 \sum_{2\leq e\leq\log X/\log 2}X^{1/e}=O(\sqrt X\log X).
\]
This covers the remaining $r=0$ choices, after harmless changes of the
constant depending on $t$. If $r\geq1$, then
$q^{r+1}\leq X/(2t)$. Since $q\geq5$, there are only $O(\log X)$
possible stages, and the number of ordered pairs $(q,r)$ is at most
\[
 \sum_{1\leq r\leq O(\log X)}(X/(2t))^{1/(r+1)}
 =O_t(\sqrt X\log X).
\]
These are upper bounds on parameter choices, so they remain valid when
two choices give the same order. The prime, stage-zero subset supplies
the lower bound; adding all other orders changes its count by
$o(N/\log N)$. This proves the assertion for distinct orders.
\end{proof}

Repeated parameterizations really occur:
$(q,r)=(5,1)$ and $(29,0)$ both give $60t$. They do not affect the
asymptotic, because at least one parameterization lies in the error
term just estimated.

The leading constant comes from the prime number theorem in the
progression $1\pmod4$. Higher prime powers and positive recurrence
stages contribute only to the error term.

Every member of $\Fcal_t$ has $\vtt(n)=2+\vtt(t)$, because
$q+1\equiv2\pmod4$ and $q$ is odd. Thus the construction supplies
orders within a single two-adic stratum for each fixed $t$; for $t=631$
they are all congruent to $4$ modulo $8$.

\subsection{The second family and the union}

Prime counting in the progression $3\pmod4$ gives, for each fixed $\lambda>1$,
\[
 \#(\mathcal G_t\cap[N,\lambda N])
 \sim\frac{(\lambda-1)N}{2t\log N}.
\]
Nonprime prime powers contribute only $O_{t,\lambda}(\sqrt N\log N)$.
For the prime parts of $\Fcal_t$ and $\mathcal G_t$, an intersection
requires $2t(p+1)=t(\ell+1)$, or $\ell=2p+1$. The two-linear-form
upper-bound sieve~\cite[Theorem~5]{sieve} gives
$O_{t,\lambda}(N/\log^2N)$ such pairs; all remaining intersections
lie in the previously bounded error terms. Hence
\begin{equation}\label{eq:FGcount}
 \#\bigl((\Fcal_t\cup\mathcal G_t)\cap[N,\lambda N]\bigr)
 \sim\frac{3(\lambda-1)N}{4t\log N}.
\end{equation}

\subsection{Including every doubling}

Put $\mathcal D_t=\{2^d n:n\in\Fcal_t,\ d\geq0\}$.
This set consists of all Sylvester doublings of orders in the first family.
Since all orders in $\Fcal_t$ have the same exact two-adic exponent,
the sets $2^d\Fcal_t$ are disjoint as $d$ varies.

\begin{corollary}\label{cor:doubling}
For every fixed $t\geq1$ and $\lambda>1$,
\[
 \#(\mathcal D_t\cap[N,\lambda N])
 \sim\frac{(\lambda-1)N}{2t\log N}.
\]
If the design for $t$ is supplied, these are Hadamard existence orders.
\end{corollary}

Each fixed doubling contributes its scaled prime count. The geometric
sum doubles the leading constant. Appendix~\ref{app:positive-counts}
justifies the uniform tail estimate needed to sum over every doubling.

\begin{corollary}\label{cor:FGdoublings}
If periodic T-matrices exist at $t$, then $\mathcal D_t^{+}$
consists of Hadamard orders and satisfies
\[
 \#(\mathcal D_t^{+}\cap[N,\lambda N])
 \sim\frac{3(\lambda-1)N}{2t\log N}
\]
for each fixed $\lambda>1$.
\end{corollary}

Unlike the single-family doublings, these output sets can overlap.
Appendix~\ref{app:positive-counts} bounds the overlaps before summing the
geometric series. At $t=631$, the leading constant is six times that
of the original undoubled $\Fcal_{631}$ count.

Theorem~\ref{thm:main} follows from Theorem~\ref{thm:uniform} and
Corollaries~\ref{cor:PaleyT}, \ref{cor:sourceproduct} and \ref{cor:multi}.
Proposition~\ref{prop:count}, \eqref{eq:FGcount} and
Corollary~\ref{cor:FGdoublings} give Corollary~\ref{cor:main-counts}.

\subsection{Distinct orders from two source parameters}

Let $\mathcal S_{t,2}$ be the orders obtained by combining two quadruples before substitution:
\[
 \mathcal S_{t,2}=\{2t(p+1)(q+1):
                   p,q\equiv1\pmod4\text{ prime}\}.
\]
Corollary~\ref{cor:sourceproduct} gives every member from two
independently chosen sources.
Two parameters do not automatically mean more distinct orders, because
such products can have repeated representations. Nevertheless the
following improvement holds.

\begin{proposition}\label{prop:two-count}
For every fixed $t\geq1$ and $\lambda>1$,
\[
 \frac{\#(\mathcal S_{t,2}\cap[N,\lambda N])}{N/\log N}
 \longrightarrow\infty.
\]
This conclusion already holds among the displayed prime-input orders,
which have exact two-adic exponent $3+v_2(t)$.
\end{proposition}

The proof fixes finitely many first inputs and uses a two-linear-form
sieve to bound overlaps between their output sets. Each input contributes
a leading constant proportional to the reciprocal of $(p+1)/2$.
These reciprocals have a divergent sum, so larger fixed collections give
arbitrarily large lower constants. Appendix~\ref{app:positive-counts}
gives the argument, with the collection fixed before $N$ tends to infinity.

\subsection{Products with Paley orders}

To count products of arbitrarily many shifted primes, we use Ford's
theorem on distinct values of multiplicative functions. De~Launey and
Gordon~\cite{density} used this theorem to obtain their general
Hadamard-order bound. The same argument counts an explicit family
built from any fixed Hadamard seed.

Let
\[
 \mathcal M_+=\left\{\prod_{j=1}^k(p_j+1):
 k\geq0,\quad p_j\text{ odd primes}\right\},
\]
where primes may repeat and the empty product is one. Fix a Hadamard
order $h$ divisible by four, and put $\mathcal E_h=h\mathcal M_+$.
The fixed design gives $h=4t$ by setting its variables equal to one;
at $t=631$ this permits $h=2524$. The companion paper also supplies
$h=7572$.

\begin{theorem}\label{thm:mixed-count}
Every order in $\mathcal E_h$ admits a real Hadamard matrix. For every
fixed $\lambda>1$,
\[
 \#\bigl(\mathcal E_h\cap[N,\lambda N]\bigr)
 =\frac{N}{\log N}
 \exp\!\left\{(C+o(1))(\log\log\log N)^2\right\},
 \qquad C=0.8178146\ldots.
\]
\end{theorem}

\begin{proof}
For every odd prime $p$, the Paley constructions give
$\HH(2(p+1))$: use the second construction when $p\equiv1\pmod4$,
and double the first when $p\equiv3\pmod4$.
Write a current order as $h'=4a$. Combining $\HH(h')$ with
$\HH(2(p+1))=\HH(4\cdot(p+1)/2)$ by the binary rule in
\eqref{eq:products} gives
\[
 \HH\bigl(8a(p+1)/2\bigr)=\HH\bigl(h'(p+1)\bigr).
\]
Induction proves existence for every member of $\mathcal E_h$.
Ford's local value-distribution theorem gives the interval count;
Appendix~\ref{app:ford} verifies its hypotheses and proves the more
precise estimate there.
\end{proof}

The displayed expression specifies the leading logarithmic factor,
rather than an asymptotic with a determined multiplicative constant.
It grows faster than $N/\log N$. Thus $\mathcal E_{4t}$ supplies
asymptotically more orders than the two base formulas together:
removing $\Fcal_t\cup\mathcal G_t$, whose interval count is
$O_{t,\lambda}(N/\log N)$, leaves the same leading logarithmic scale.

\section{Further ingredients and questions}

Any further full orthogonal design of type $(t,t,t,t)$ gives the first
prime-power family and its mixed products. When the design comes from
periodic T-matrices, the second Paley-based family is available as well.
The roles of the two ingredients are separate: a different fixed design
changes $t$, while a different family of symmetric Williamson-type
quadruples supplies new widths for substitution.

The substitution requires symmetry, commutativity and the norm identity
\eqref{eq:Asum}. Turyn's starters and Spence's recurrence provide one
uniform supply. A natural next problem is to find further families of
quadruples satisfying those identities, or products that exploit more
of their structure. Appendix~\ref{app:density} analyzes the coverage
of the present completed-matrix products under their stated source
assumptions.

\appendix
\section{The structured products}\label{app:structured}

\subsection{The symmetric Williamson-type product}

\begin{proof}[Proof of Proposition~\ref{prop:WTproduct}]
Here is the block construction, including the properties needed for
iteration.  For the first quadruple $A,B,C,D$, put
\[
 E=(A+B)/2,\quad F=(A-B)/2,\quad
 G=(C+D)/2,\quad K=(C-D)/2,
\]
and define
\[
 T_1=\begin{pmatrix}E&0\\0&E\end{pmatrix},\quad
 T_2=\begin{pmatrix}F&0\\0&F\end{pmatrix},\quad
 T_3=\begin{pmatrix}0&G\\G&0\end{pmatrix},\quad
 T_4=\begin{pmatrix}0&K\\K&0\end{pmatrix}.
\]
The $T_i$ have disjoint supports partitioning all positions and satisfy $\sum_iT_iT_i^{\mathsf T}=2uI$.
For the second quadruple $X,Y,Z,W$, form
\begin{align*}
 L&=T_1\otimes X+T_2\otimes Y+T_3\otimes Z+T_4\otimes W,\\
 M&=-T_1\otimes Y+T_2\otimes X+T_3\otimes W-T_4\otimes Z,\\
 N&=-T_1\otimes Z-T_2\otimes W+T_3\otimes X+T_4\otimes Y,\\
 P&=-T_1\otimes W+T_2\otimes Z-T_3\otimes Y+T_4\otimes X.
\end{align*}
Their entries are signs by the support partition. Expanding their Gram
products, symmetry and commutativity in each tensor factor cancel the cross
terms, giving
\[
 LL^{\mathsf T}+MM^{\mathsf T}+NN^{\mathsf T}+PP^{\mathsf T}
 =\Bigl(\sum_iT_iT_i^{\mathsf T}\Bigr)\otimes
   (XX^{\mathsf T}+YY^{\mathsf T}+ZZ^{\mathsf T}+WW^{\mathsf T})
 =8uvI.
\]
All four $T_i$ belong to the algebra generated by the old symmetric
commuting matrices and the two-by-two swap matrix. Thus they are symmetric
and commute. The four outputs belong to the tensor product of this algebra
with the algebra generated by $X,Y,Z,W$, so they too are symmetric and
commute. This proves the form of the classical product used here.

\end{proof}

\subsection{T-matrices and negacyclic blocks}

\begin{proof}[Proof of Lemma~\ref{lem:Tblock}]
Write the given Hadamard matrix as $(N_{kj})_{k,j=1}^4$. Set
$A_j=\sum_kT_k\otimes N_{kj}$. Each entry is a sign, since the
supports of the $T_k$ partition the entries. Orthogonality of the block
rows gives
\[
 \sum_jN_{kj}N_{\ell j}^{\mathsf T}=4s\delta_{k\ell}I_s,
\]
so
\[
 \sum_jA_jA_j^{\mathsf T}
 =\sum_{k,\ell}T_kT_\ell^{\mathsf T}\otimes
                \sum_jN_{kj}N_{\ell j}^{\mathsf T}
 =4stI_{st}.
\]
The $A_j$ lie in the commutative, transpose-closed algebra generated by
$P_t\otimes I_s$ and $I_t\otimes Q_s$, where $P_t$ is the ordinary
cyclic shift. Let $R_t$ send an index $x$ of $C_t$ to $-x$ and let
$J_s$ be the back-diagonal permutation. Then
$R=R_t\otimes J_s$ is a symmetric permutation involution, and
\[
 R_tP_tR_t=P_t^{\mathsf T},\quad
 J_sQ_sJ_s=Q_s^{\mathsf T},\quad
 RA_j^{\mathsf T}=A_jR.
\]
For $A=A_1,B=A_2,C=A_3,D=A_4$, use the Goethals--Seidel array
\[
 \begin{pmatrix}
 A&BR&CR&DR\\
 -BR&A&D^{\mathsf T}R&-C^{\mathsf T}R\\
 -CR&-D^{\mathsf T}R&A&B^{\mathsf T}R\\
 -DR&C^{\mathsf T}R&-B^{\mathsf T}R&A
 \end{pmatrix}.
\]
All its entries are signs. Its diagonal Gram blocks equal
$\sum_jA_jA_j^{\mathsf T}=4stI$; its off-diagonal blocks cancel by
commutativity and the displayed reflection identity. Thus its order
and Gram scale are both $4st$.
\end{proof}

\subsection{The four-block form of the Paley matrix}

The block input can alternatively be obtained from a negaperiodic
Golay pair of length $2s=(q+1)/2$, whose existence is proved
in~\cite[Proposition~8]{ngpairs}. Proposition~2 there gives
\[
 H=\begin{pmatrix}A&B\\-B^{\mathsf T}&A^{\mathsf T}\end{pmatrix},
 \qquad A,B\in\mathbb R[Q_{2s}].
\]
This matrix commutes with
$\operatorname{diag}(Q_{2s}^2,Q_{2s}^2)$.
Ordering the even and odd coordinates separately inside each block
conjugates $Q_{2s}^2$ to $\operatorname{diag}(Q_s,Q_s)$.
The reordered $H$ therefore has sixteen blocks in $\mathbb R[Q_s]$,
which is sufficient for Lemma~\ref{lem:Tblock}. The following proof also
identifies the block form directly in the Paley matrix.

\begin{proof}[Proof of Lemma~\ref{lem:Paleyfourblocks}]
Put $s=(q+1)/4$. Choose an element $h$ of order $2s$ in the norm-one
subgroup of $\F_{q^2}^{\times}$. Multiplication by $h$ is an element
$g$ of $\mathrm{SL}_2(\F_q)$ and satisfies $g^s=-I$.
Its action on the projective line has four orbits of length $s$.
Indeed, if $h^jv=\lambda v$ for a nonzero $v\in\F_{q^2}$ and
$\lambda\in\F_q$, division by $v$ gives $h^j=\lambda$.
The norm-one subgroup meets $\F_q^\times$ only in $\{1,-1\}$, so
the smallest positive projective period is $s$.

Choose representatives $v_x$ for the projective points and let $\chi$
be the quadratic character of $\F_q$. Set $S_{xx}=0$ and
$S_{xy}=\chi(\det(v_x,v_y))$ for $x\ne y$.
Because $\chi(-1)=-1$, $S$ is skew-symmetric. Each row has squared norm
$q$; for two distinct rows use their lines as coordinate axes to see
that the cross sum is $\sum_{z\in\F_q}\chi(-z)=0$.
Thus $SS^{\mathsf T}=qI$ and $H=I+S$ is the Paley Hadamard matrix.
Changing representatives switches the corresponding rows and columns.

Write $gv_x=c_xv_{gx}$. Determinant preservation gives
\[
 S_{xy}=\chi(c_x)\chi(c_y)S_{gx,gy}.
\]
Hence $g$ induces a signed permutation preserving $H$ by simultaneous
row and column action. Its sign product around each orbit is
$\chi(-1)=-1$, since $g^s=-I$. A diagonal sign switch makes the first
$s-1$ steps positive and the final step negative on every orbit.
After this switch and ordering by the four orbits, the automorphism
is $\operatorname{diag}(Q_s,Q_s,Q_s,Q_s)$.
Every matrix block commutes with $Q_s$. The signed shift is a companion
matrix with cyclic vector and minimal polynomial $x^s+1$, so its
centralizer is $\mathbb R[Q_s]$. All sixteen blocks are therefore
negacyclic, as required.
\end{proof}

\section{Counting doublings and two-source products}\label{app:positive-counts}

\subsection{The doubling constant}

\begin{proof}[Proof of Corollary~\ref{cor:doubling}]

Every member of $\mathcal F_t$ has exact two-adic exponent $2+v_2(t)$.
Thus the sets $2^d\mathcal F_t$ are disjoint. The nonprime prime powers
and positive recurrence stages contribute at most
\[
 \sum_{d\geq0}O_t\left(\sqrt{\lambda N/2^d}
                              \log(2+\lambda N/2^d)\right)
 =O_{t,\lambda}(\sqrt N\log N).
\]
The sum stops when the scaled cutoff falls below the smallest source
order. It remains to count the prime, stage-zero members.
For each fixed $d$, their count is asymptotic to
$2^{-d}(\lambda-1)N/(4t\log N)$ by the prime number theorem in the
progression $1\pmod4$.

To justify summation, fix $D$. For
$D<d\leq\frac{\log N}{2\log 2}$, the standard prime-counting upper bound
gives $O_{t,\lambda}(N/(2^d\log N))$ terms, uniformly in this range.
For larger $d$, even counting all positive integers below
$\lambda N/2^d$ gives $O_\lambda(\sqrt N)$ in total.
Consequently the omitted tail, divided by $N/\log N$, has limiting
upper bound $O_{t,\lambda}(2^{-D})$. First let $N$ tend to infinity,
then let $D$ tend to infinity. The geometric sum
$\sum_{d\geq0}2^{-d}=2$ gives the asserted constant.
\end{proof}

\subsection{Doubling both base families}

\begin{proof}[Proof of Corollary~\ref{cor:FGdoublings}]
For the prime parts, fix a finite doubling range $0\leq d\leq D$.
Each scaled $\Fcal_t$ part contributes leading constant
$2^{-d}(\lambda-1)/(4t)$, and each scaled $\mathcal G_t$ part
contributes $2^{-d}(\lambda-1)/(2t)$.
Two pieces with distinct scale coefficients intersect only when two
nonproportional fixed linear forms are prime. Their intersection has
size $O_{D,t,\lambda}(N/\log^2N)$ by the upper-bound sieve.
If the coefficients are equal across the two types of piece, their
primes lie in the disjoint progressions $1$ and $3$ modulo four, so the
intersection is empty. The finite union therefore has the sum of the
leading constants.

The nonprime prime powers and positive recurrence stages contribute
$O_{t,\lambda}(\sqrt N\log N)$ after summing over all doublings, as
in Corollary~\ref{cor:doubling}. The remaining prime tail with
$D<d\leq\frac{\log N}{2\log 2}$ contributes at most
$O_{t,\lambda}(2^{-D}N/\log N)$, uniformly in $N$; larger $d$
contribute $O_{t,\lambda}(\sqrt N)$ even if every integer is counted.
First let $N$ tend to infinity, then let $D$ grow. The finite sum tends
to twice the constant $3(\lambda-1)/(4t)$ in \eqref{eq:FGcount}.
\end{proof}

\subsection{The two-source lower bound}

\begin{proof}[Proof of Proposition~\ref{prop:two-count}]

For each prime $p\equiv1\pmod4$ put $a_p=(p+1)/2$.
Fix any finite set $B$ of distinct such values. For $a\in B$ let
\[
 E_a=\{4ta(q+1):q\equiv1\pmod4\text{ prime}\}.
\]
Corollary~\ref{cor:sourceproduct}, with the first prime fixed,
gives these orders.
For each fixed $a$,
\[
 \#(E_a\cap[N,\lambda N])
 \sim\frac{\lambda-1}{8ta}\frac N{\log N}.
\]
If $a\ne b$, write $a=ga'$, $b=gb'$ with $(a',b')=1$.
An intersection requires $q=b'h-1$ and $q'=a'h-1$ for an integer
$h=O_{a,b,t,\lambda}(N)$. The two distinct linear forms have nonzero
determinant. The classical two-linear-form upper-bound sieve therefore
gives
\[
 \#(E_a\cap E_b\cap[N,\lambda N])
 =O_{a,b,t,\lambda}(N/\log^2N).
\]
Only fixed coefficients are used here. The upper and lower finite-union
bounds imply
\[
 \liminf_{N\to\infty}
 \frac{\#(\mathcal S_{t,2}\cap[N,\lambda N])}{N/\log N}
 \geq\frac{\lambda-1}{8t}\sum_{a\in B}\frac1a.
\]
Partial summation of the prime number theorem in the progression
$1\pmod4$ gives
\[
 \sum_{\substack{p\leq Y\\p\equiv1\pmod4}}\frac1{a_p}
 \sim\log\log Y,
\]
so these finite reciprocal sums are unbounded. Given any desired lower
constant, choose $B$ first and then take $N$ sufficiently large for
that fixed choice. This proves convergence to infinity, without any
uniform estimate in a growing set $B$. Finally $a_p$ and $a_q$ are odd,
so $v_2(8ta_pa_q)=3+v_2(t)$ for every displayed order.
\end{proof}

The sieve input in the two-source proof is the classical upper bound for
two distinct linear forms with fixed integer coefficients. A precise
statement is reproduced as Theorem~5 of~\cite{sieve}, with its reference
to Halberstam and Richert. This proof supplies no explicit rate for the
diverging factor, and it does not assume that the full two-parameter
map is injective.

\section{A density bound for the stated product closure}\label{app:density}

This appendix concerns the completed-matrix product grammar defined
below, starting with the stated seed sets. The grammar concerns orders
of completed matrices; it does not describe every intermediate structured
object or arbitrary iteration of other constructions. It makes no
assertion that a Hadamard matrix fails to exist at
any other admissible order. All logarithms are natural.

There are $(\lambda-1)N/4+O(1)$ admissible multiples of four in
$[N,\lambda N]$. By Corollary~\ref{cor:main-counts}, the proportion supplied by
$\Fcal_{631}$ alone is asymptotic to $1/(631\log N)$. This tends to
zero, although the number supplied tends to infinity. We now examine
the larger set obtained by combining its orders with the stated products.

Small gaps and positive density must also be distinguished. A recent
preprint of Mark~\cite{mark}, using sparse multi-base representations and
Golay constructions, gives exact Hadamard gaps of size $x^{o(1)}$.
That is an existing result about the full known existence set, not a
consequence of the family studied here. A set with such gaps can still
have density zero. We make no claim to improve the best general gap
or density bounds.

\subsection{A bound on the number of sources}

Let $\Acal\subseteq\N$ contain $1$, and suppose $\HH(4a)$ has been
established for each $a\in\Acal$. Write
\[
 A(x)=\#\{a\in\Acal:a\leq x\}.
\]
Our assumption will be
\begin{equation}\label{eq:thin}
 A(x)=O\bigl(x/\log(2x)\bigr).
\end{equation}
It holds if the source orders consist of the plain source family
$\Fcal_1$, the two base families $\Fcal_{631}$ and
$\mathcal G_{631}$, any finite list of completed orders, and all Paley
orders. Indeed Proposition~\ref{prop:count}, or its proof with an upper
cutoff, gives the required estimate for both $\Fcal_1$ and
$\Fcal_{631}$. The normalized
Paley parameters are $(q+1)/4$ for prime powers $q\equiv3\pmod4$ and
$(q+1)/2$ for prime powers $q\equiv1\pmod4$. Prime counting and the
elementary bound for nonprime prime powers give \eqref{eq:thin} for
each. The same elementary bound applies to $\mathcal G_{631}$.
A finite set adds $O(1)$ to the count. A fixed finite collection
of geometric families, such as an additional family $u\,3^r$, adds
only $O(\log x)$ terms and can be included as well.

The normalization uses the full integer $a=n/4$, not just the odd part
of the order. Removing unbounded powers of two from the inputs would
change the set to which the counting hypothesis applies.

\subsection{Powers of two bound the number of leaves}

Let $\Ccal(\Acal)$ be the smallest set of orders containing all $4a$,
$a\in\Acal$, and closed under \eqref{eq:products}, Kronecker products,
and doubling. Factors of orders $1$ and $2$ are absorbed by the identity
operation and doubling.

\begin{lemma}\label{lem:budget}
Every construction expression with $k$ source leaves has the form
\begin{equation}\label{eq:budgetform}
 n=4\cdot2^b\prod_{i=1}^ka_i,
 \qquad a_i\in\Acal,\qquad b\geq\frac7{11}(k-1).
\end{equation}
Consequently, if $\vtt(n)=j\geq2$, then
\begin{equation}\label{eq:budget}
 k\leq1+\left\lfloor\frac{11(j-2)}7\right\rfloor.
\end{equation}
\end{lemma}

\begin{proof}
The ratios of cost to leaf reduction for the three rules are $1$,
$2/3$, and $7/11$. The Kronecker ratio is $2$; doubling adds cost
without adding leaves. Summing over the tree gives \eqref{eq:budgetform}.
Since every $a_i$ is an integer, $b\leq j-2$, which proves
\eqref{eq:budget}.
\end{proof}

The leaf bound is sharp for this arithmetic model. Given an integer
budget $B=7s+r$, $0\leq r\leq6$, use $s$ twelve-input nodes,
$\lfloor r/2\rfloor$ four-input nodes and $r\bmod2$ binary nodes.
Their leaf reduction is
\[
 11s+3\lfloor r/2\rfloor+(r\bmod2)=\lfloor11B/7\rfloor.
\]
The last equality follows by checking $r=0,\ldots,6$. Assigning the
known source $\HH(4)$ to every leaf realizes equality with odd normalized
inputs. Extra factors of two in an input consume part of the same budget.

\subsection{A fixed number of factors remains sparse}

\begin{lemma}\label{lem:productsparse}
Under \eqref{eq:thin}, for every fixed $k\geq1$ and $\lambda>1$,
\[
 \#\{a_1\cdots a_k\in[N,\lambda N]:a_i\in\Acal\}
 =O_{\Acal,k,\lambda}\!\left(
       \frac N{\log N}(\log\log N)^{k-1}\right).
\]
\end{lemma}

\begin{proof}
Partial summation in \eqref{eq:thin} gives
\[
 S(X):=\sum_{\substack{a\in\Acal\\a\leq X}}\frac1a
       =O_{\Acal}(\log\log(3X)).
\]
It suffices to count ordered tuples. A tuple with product at least
$N$ has a largest factor at least $N^{1/k}$. Choose its position in
at most $k$ ways and denote the product of the other factors by $B$.
Then $B\leq\lambda N^{1-1/k}$, so the largest factor has at most
\[
 A(\lambda N/B)\leq
 O_{\Acal,\lambda}\!\left(\frac{kN}{B\log N}\right)
\]
possibilities. Sum this bound over the other factors. Enlarging each of
their ranges to $[1,\lambda N]$ bounds the sum of their reciprocal
products by $S(\lambda N)^{k-1}$. Thus the number of tuples is at most
$O_{\Acal,\lambda}(k^2N S(\lambda N)^{k-1}/\log N)$, which proves
the assertion for fixed $k$. Ties for the largest factor only overcount.
\end{proof}

\begin{theorem}\label{thm:zero}
If \eqref{eq:thin} holds, then for every fixed $\lambda>1$,
\[
 \#\bigl(\Ccal(\Acal)\cap[N,\lambda N]\bigr)=o(N).
\]
Equivalently, the fraction of admissible multiples of four certified by
this closure tends to zero in every such interval.
\end{theorem}

\begin{proof}
First fix $j\geq2$ and count outputs for which $\vtt(n)=j$.
By Lemma~\ref{lem:budget}, both $b$ and $k$ in
\eqref{eq:budgetform} range over finite sets depending only on $j$.
For each choice, the product of the $a_i$ lies in
\[
 \left[\frac N{4\cdot2^b},
       \frac{\lambda N}{4\cdot2^b}\right].
\]
Lemma~\ref{lem:productsparse} gives $o(N)$ possibilities. Summing over
these finite choices proves the same bound in each fixed $j$ stratum.

Now fix $J\geq3$. The finitely many strata $2\leq j<J$ contribute
$o(N)$ in total. Every remaining order is divisible by $2^J$, so there
are at most $(\lambda-1)N/2^J+O(1)$ of them in the interval. Divide by
$(\lambda-1)N/4+O(1)$, the number of admissible multiples of four. The
limiting upper fraction is at most $2^{2-J}$. Letting $J$ tend to
infinity gives zero.
\end{proof}

In particular, Theorem~\ref{thm:zero} allows all generic Paley seeds,
the plain source family and the two base families. The mixed products in
Corollary~\ref{cor:multi} use exactly these inputs. Their orders can be
doubled $k-1-c(k)$ times to give the Hadamard orders in
Corollary~\ref{cor:sourceproduct}, because $c(k)\leq k-1$.
Thus this expanded order grammar also contains those orders from structured products, without asserting closure of the structured quadruples under
arbitrary operations. The proof uses the source count and the positive power-of-two cost
of combining more inputs. Construction monoids of Hadamard orders
are studied in~\cite{density}.

The theorem shows that iterating the specified completed-matrix
products from these seed sets cannot
establish an almost-all theorem. A route past this obstruction must
change a hypothesis, for example by providing a source set with a
larger counting function, or a composition law without a fixed positive
two-adic cost per added source. Either change would require a separate
proof of what it covers.

\section{The precise count for products with Paley orders}\label{app:ford}

We give the detailed application of Ford's theorem used in
Theorem~\ref{thm:mixed-count}. In addition to its displayed leading
scale, the argument gives bounds within fixed multiplicative constants
of the function
\[
 \mathfrak B(x)=\frac{x}{\log x}
 \exp\!\left\{C(\log_3 x-\log_4 x)^2+D\log_3 x
       -(D+\tfrac12-2C)\log_4 x\right\},
\]
where $C=0.8178146464\ldots$ and $D=2.1769687436\ldots$ are Ford's
constants~\cite[Theorem~1]{ford}. More precisely, for every fixed
$\lambda>1$ and Hadamard order $h$ divisible by four,
\begin{equation}\label{eq:ford-precise}
 \#\bigl(\mathcal E_h\cap[N,\lambda N]\bigr)
 \asymp_{\lambda,h}\mathfrak B(N).
\end{equation}

\begin{proof}[Proof of the counting assertion in Theorem~\ref{thm:mixed-count}]
Define a multiplicative function $f$ by
\[
 f(2^a)=4^a,\qquad f(p^a)=(p+1)^a
       \quad(p\text{ odd prime},\ a\geq1),\qquad f(1)=1.
\]
Its range is exactly $\mathcal M_+$. One inclusion follows because the
factor $4=f(2)$ is already the generator $3+1$. For the reverse inclusion,
map a product $\prod_{p\text{ odd}}(p+1)^{a_p}$ to the integer
$\prod_{p\text{ odd}}p^{a_p}$. Thus equality of the ranges requires no
injectivity of the prime-product parameterization.

The function meets Ford's hypotheses~\cite[Theorem~14]{ford}.
The set $\{f(p)-p:p\text{ prime}\}$ equals $\{1,2\}$.
Also $f(n)\geq n$, so for any fixed $0<\delta<1/2$,
\[
 \sum_{n\text{ square-full}}\frac{n^\delta}{f(n)}
 \leq\sum_{n\text{ square-full}}n^{-(1-\delta)}<\infty.
\]
The last series converges by its Euler product: the nonconstant term at
$p$ is $\sum_{a\geq2}p^{-a(1-\delta)}=O_\delta(p^{-2(1-\delta)})$,
and $2(1-\delta)>1$.

Let $V_f(x)$ count the distinct values of $f$ up to $x$.
Ford's Theorems~1 and~14 give $V_f(x)\asymp\mathfrak B(x)$.
His Theorems~4 and~14 give the local estimate
\[
 V_f(x+y)-V_f(x)
 \asymp\frac{y}{x+y}V_f(x+y)
\]
when $y\geq x^\theta$ and $\theta<1$ is admissible in the prime-interval
estimate stated there. For example, one may use $\theta=0.525$.
For fixed $\lambda>1$, take $x=N/h$ and $y=(\lambda-1)N/h$; the
required inequality holds for all sufficiently large $N$.
Multiplication by $h$ is injective, so the left side counts
$\mathcal E_h\cap(N,\lambda N]$. Inclusion of the lower endpoint
changes the count by at most one. Finally,
$\mathfrak B(\lambda N/h)\asymp_{\lambda,h}\mathfrak B(N)$, which
proves \eqref{eq:ford-precise}. Expanding the exponent and absorbing
bounded multiplicative constants into $o((\log_3 N)^2)$ gives the
shorter expression in Theorem~\ref{thm:mixed-count}.
\end{proof}

\section{A further consequence for inequivalent matrices}\label{app:matrix}

The same finite constructions also give families of mutually
inequivalent matrices at a fixed order. The companion paper~\cite{companion}
supplies two matrices at order $h=885924$: the scalar-restriction
representative $A$ has rank $r_A=246090$ over $\F_3$, while the standard
Paley-I representative $B$ has rank $r_B=442962$.

For $m=2^\ell$ let $W_{u,v}=(-1)^{u\cdot v}$ be the Sylvester matrix,
indexed by $u,v\in\F_2^\ell$. Choose an order-$h$ Hadamard block $K_v$
independently for each $v$ and define
\[
 H_{(u,i),(v,j)}=W_{u,v}(K_v)_{i,j}.
\]
This classical block construction also appears in research notes on
Hadamard permanents in Davis's repository~\cite{cinna-blocks}. That
exposition suggested applying it to the two matrices above.

\begin{proposition}\label{prop:matrix-bootstrap}
For every $\ell\geq0$, the block construction gives at least $2^\ell+1$
pairwise inequivalent real Hadamard matrices of order $885924\cdot2^\ell$.
Their ranks over $\F_3$ are
\[
 2^\ell\cdot246090+k\cdot196872,\qquad 0\leq k\leq2^\ell.
\]
Equivalence may include independent signed row and column permutations
and transposition.
\end{proposition}

\begin{proof}
There is an exact factorization
$H=(W\otimes I_h)\operatorname{diag}(K_v)$.
Its entries are signs and its Gram matrix is
$(W\otimes I_h)(hI)(W^{\mathsf T}\otimes I_h)=mhI$.
Since $WW^{\mathsf T}=mI$ and $3\nmid m$, $W$ is invertible over
$\F_3$, so the rank of $H$ is the sum of the ranks of the $K_v$.
Choose $k$ copies of $B$ and $m-k$ copies of $A$. The displayed ranks
are distinct, and signed permutations and transposition preserve rank.
\end{proof}

For example, at order $1771848$ the three resulting ranks are
$492180$, $689052$ and $885924$. One explicit choice puts $B$ in the
first $k$ column blocks and $A$ in the rest. Only the two seed ranks
enter the calculation.

Thus the construction gives $m+1$ distinct equivalence classes at
orders already obtained by doubling $885924$. The rank argument
certifies $m+1$ classes among the $2^m$ block assignments; comparison
with other published representatives is a separate question.

\section{Reproduction and proof scope}\label{app:scope}

The \href{https://github.com/sashakolpakov/butson_towers}{Butson Towers repository}
contains Lean proofs of the matrix constructions
and counts of distinct orders, including the fixed-seed bound from
Ford's estimates and the density-zero theorem for the stated product rules.
Lean also verifies both ranks at order $885924$ and the resulting count
of inequivalent matrices at every doubling. The analytic inputs include
Ford's estimates, the prime number theorem in the two odd classes
modulo four, and an upper-bound sieve for two linear forms.
The \href{https://github.com/sashakolpakov/butson_towers/blob/6e57f674312be145bea45dc99ca57f6bf7a66183/formal/MULTIPLICATIVE_ORDERS_VERIFICATION.md}{proof inventory at revision \texttt{6e57f67}}
gives the statements and their other classical inputs. For the particular
Paley matrix, Lean starts from Delsarte, Goethals and Seidel's negacyclic
conference form~\cite[Corollary~7.2]{dgs} and checks the equivalence
to the sixteen blocks of Lemma~\ref{lem:Paleyfourblocks}. From a repository
checkout, \texttt{./scripts/check\_formal.sh} builds the proofs and checks
their dependencies.

To run the four finite checks, clone the repository and install its
Python dependencies in a virtual environment. Use Python~3.11 or later.
\begin{verbatim}
git clone https://github.com/sashakolpakov/butson_towers.git
cd butson_towers
python3 -m venv .venv
. .venv/bin/activate
python -m pip install -e '.[dev]'
\end{verbatim}
From this directory, run the arithmetic check with

\begin{verbatim}
python -m theory.code.density_checks \
  --ledger certificates/scalar-lift/completed-order-inventory-v3.json \
  --output /tmp/hadamard-interval-counts.json
\end{verbatim}
The default parameters are $t=631$ and maximum order $10^9$. The
program counts distinct orders, records collisions, checks their exact
powers of two, and independently verifies the leaf budget through 128
and the minimum-cost formula through 256 leaves. Passing a different
\texttt{--t} changes the conditional arithmetic family. A new
parameter requires its own design certificate.

The other three checks run from the same directory.
\begin{verbatim}
python -m theory.code.structured_sources \
  --output /tmp/structured-source-controls.json
python -m theory.code.paley_t_product --prime 43 \
  --output /tmp/paley-t-product.json
python -m theory.code.block_bootstrap \
  --output /tmp/block-bootstrap.json
\end{verbatim}
The first checks small structured source products, the mixed-input
orders for three, four and twelve sources, and their comparison with
using the ordinary order-$2524$ matrix as a separate input. The second checks a prime-field Paley block construction and
uses the explicit periodic T-matrices, with an implicit final matrix.
The all-prime-power theorem is proved mathematically; this finite command
does not enumerate general extension fields. The third checks full Gram matrices
and modular ranks for small examples, and derives the large block-family ranks
from the exact order-$885924$ rank certificate. These commands use implicit
entry formulas for large matrices and do not allocate their full arrays
or repeat a dense rank calculation at that order.
The following commands run the tests for these four programs and
rebuild this manuscript.
\begin{verbatim}
python -m pytest -q theory/tests/test_density_checks.py \
  theory/tests/test_structured_sources.py \
  theory/tests/test_paley_t_product.py theory/tests/test_block_bootstrap.py
make paper-theory
\end{verbatim}

The all-parameter induction and the analytic counting consequences are
proved in the text, using the stated prime-counting, sieve and Ford
theorems. The finite programs check the stated examples and arithmetic identities.
The general counting results use the cited analytic theorems.
The fixed design at $t=631$ and its exact verification are given
in~\cite{companion}. The completed-order ledger and the original Lean formalization belong
to that companion work; the present paper adds mathematical consequences
and finite executable controls.

\end{document}